\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=27mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,61,82}
\definecolor{link}{RGB}{0,99,103}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,pdfauthor={Jian-Tong Hou}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\one}{\mathbf{1}}

\newcommand{\cF}{\mathcal F}

\newcommand{\pmname}{Pineda Montoya and Men{\dj}u{\v{s}}i{\'c}}
\newcommand{\byline}{Written by ChatGPT (OpenAI) in collaboration with Jian-Tong Hou}
\newcommand{\paperhead}[2]{%
\pagestyle{fancy}\fancyhf{}\fancyhead[L]{\small\color{ink}#1}
\fancyhead[R]{\small\color{ink}Tensor geometry}\fancyfoot[C]{\thepage}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}#2\par}
\medskip
{\normalsize\byline\par}
\smallskip{\small Research preprint\quad$\cdot$\quad 4 January 2027\par}
\end{center}}
\hypersetup{pdftitle={Recovering the ground field from tensor restriction order and partial direct sums}}
\begin{document}
\paperhead{Ground fields and partial direct sums}{Recovering the ground field from tensor\\[2pt] restriction order and partial direct sums}
\begin{abstract}
For ungraded tensors over any field on $d\geq3$ unnamed sites, we recover both $d$ and the ground field up to isomorphism from zero, the exact restriction order and partial direct sums at tensor rank at most 15. We extract a triple using rank-two restrictions. Padding introduces extra branch indices at the other sites, but they disappear in comparisons with supported outputs. This allows every test in the three-site proof of \pmname\ to run within the same bound of 15. A separate reduction at rank 30 recovers the full three-site rank-15 sum relation. Neither reduction requires tensor multiplication.
\end{abstract}
\noindent\textbf{Research and writing.} Jian-Tong Hou proposed the research direction and questioned the arguments. ChatGPT (OpenAI) developed mathematical arguments in dialogue with Hou and wrote the English text, including the proofs. Hou is the human contributor. No formal verification or institutional endorsement is claimed.

\section{The question and the reduction}

Can a tensor comparison detect the field of coefficients after every coordinate has been forgotten? At two sites the answer is negative. Matrices are classified under mutual restriction by rank, with the usual order, addition and multiplication on nonnegative integers. A third site allows one to encode projective configurations. The question here is how to find three sites when even the number of sites has been forgotten.

Pineda Montoya asks for field reconstruction from the ungraded ordered semiring at three or more sites \cite[\S21, question (2)]{P}. The three-site input we use is \cite[Theorem D]{PM}. Our contribution is a reduction from any number of sites, including the bookkeeping needed to restrict all operations to bounded rank. In particular, merely adjoining trivial factors to three-site tensors fails to preserve direct sums.

Let $D$ be a finite set of $d$ sites. All vector spaces are finite-dimensional over $k$. For tensors with possibly different local spaces write
\[
 X\leq Y\quad\Longleftrightarrow\quad
 X=\left(\bigotimes_{i\in D} f_i\right)Y
 \quad\text{for some local linear maps } f_i.
\]
Pass to classes under mutual restriction. Write $A_D(k)$ for the resulting ordered semiring, with block direct sum $\oplus$ and tensor product regrouped by site, as in the restriction formalism of \cite{S}. Write $\one$ for a nonzero pure tensor and $\Delta_n=n\cdot\one$ for the sum of $n$ copies of $\one$, with $\Delta_0=0$. The convention $X\leq Y$ points from the output to the available input.

\begin{definition}
Let $\cF_{d,H}(k)$ be the interval $[0,\Delta_H]$ with zero, its induced order and the ternary relation
\[
  \mathsf{Sum}(a,b,c)\quad\Longleftrightarrow\quad a\oplus b=c .
\]
All three arguments must lie in the interval. The notation suppresses the choice of $D$. We retain neither a list of sites nor the product operation.
\end{definition}

The least $n$ with $X\leq\Delta_n$ is the tensor rank $R(X)$. Indeed the images of the $n$ diagonal terms form a pure-tensor decomposition and conversely such a decomposition specifies the maps on basis vectors. Every nonzero tensor restricts to $\one$ by selecting a nonzero coefficient. Thus the structure recognizes $\one$ as its least nonzero element and recognizes $\Delta_n$ for $n\leq H$ by successive sums. The bound on rank need not bound the cardinality of the interval.

\begin{theorem}\label{thm:field}
Fix $H\geq15$. For $d,d'\geq3$ and arbitrary fields $k,k'$,
\[
 \cF_{d,H}(k)\cong\cF_{d',H}(k')
 \quad\Longleftrightarrow\quad d=d'\ \text{and}\ k\cong k'.
\]
The same equivalence holds for the full ordered semirings.
\end{theorem}

Two bounds play different roles. The next theorem suffices for a quick proof at $H=30$ by applying \cite[Theorem D]{PM} as stated. To obtain $H=15$ we will check each use of addition in the proof of that theorem.

\begin{theorem}\label{thm:transfer}
For $d\geq3$ and $h\geq2$, the structure $\cF_{d,2h}(k)$ determines $d$ and a copy of $\cF_{3,h}(k)$ up to isomorphism. The construction requires a choice from a nonempty definable set, and every choice yields the same isomorphism type.
\end{theorem}

\section{Finding the sites that a tensor uses}

For a nonzero $X$ write $r_i(X)$ for the rank of the flattening onto site $i$, and call $i$ active if $r_i(X)>1$. The image of that flattening is the smallest local space needed at $i$. Restricting to these images changes no class, since inclusions and linear projections give restrictions both ways. Each local rank is monotone under restriction. An inactive site can be factored out as a single vector.

For $S\subseteq D$ with $|S|\geq2$ let $D_S$ denote the binary diagonal on $S$ padded by a one-dimensional factor at every other site. Put $E_{ij}=D_{\{i,j\}}$.

\begin{lemma}\label{lem:interval}
The interval $[\one,\Delta_2]$ consists of $\one$ and one $D_S$ for each subset of size at least two. Moreover $D_S\leq D_T$ exactly when $S\subseteq T$.
\end{lemma}
\begin{proof}
A nonzero restriction of $\Delta_2$ that is not pure is the sum of two nonzero pure tensors. Factor out the directions in which the two local vectors are proportional, absorbing the scalar into a remaining factor. There are at least two independent pairs, since otherwise the sum would be pure or zero. Using the pairs as local bases yields $D_S$. Monotonicity of the local ranks forces the inclusion. Conversely, at the sites in $T\setminus S$ send the two basis vectors to the same nonzero vector.
\end{proof}

Consequently
\[
 |[\one,\Delta_2]|=2^d-d,\qquad
 |[\one,D_S]|=2^{|S|}-|S|.
\]
The first expression increases strictly for $d\geq2$. Choose any $z$ in this interval with $|[\one,z]|=5$, counting both endpoints. Then $z=D_S$ for a triple $S$. The elements covering $\one$ in $[\one,\Delta_2]$ are exactly the $E_{ij}$. Call their set $C$.

\begin{lemma}\label{lem:edge}
Over every field, for $X\ne0$,
\[
 r_i(X)>1\quad\Longleftrightarrow\quad
 E_{ij}\leq X\quad\text{for some }j\ne i .
\]
\end{lemma}
\begin{proof}
The reverse implication follows by flattening. For the forward implication contract all sites other than $i$ against covectors. This defines a multilinear map $F$ whose values span the minimal local space at $i$, because pure covectors span the tensor product of the dual spaces.

Any two tuples with nonzero output can be connected by changing one coordinate at a time while keeping the output nonzero. To see this, induct on the number of inputs, the one-input case being immediate. With the two prefixes fixed, the two maps in the last variable have proper kernels. Choose a common last coordinate outside their union. This works even over the two-element field, since the union of two proper linear subspaces is proper. Change the last coordinate to this common value, use induction on the prefixes with that value fixed, and then restore the desired last coordinate.

If $r_i(X)>1$, start and finish with linearly independent outputs. Some adjacent outputs are then independent. At their changing coordinate $j$ the remaining two-site tensor has matrix rank at least two. Projecting it down to rank two gives $E_{ij}$, with the other sites contracted to one-dimensional factors.
\end{proof}

Within the given interval define the predicate
\begin{equation}\label{eq:support}
 P_z(X)\quad\Longleftrightarrow\quad
 \text{for every }u\in C,\quad u\leq X\ \Longrightarrow\ u\leq z .
\end{equation}
The predicate includes zero. For a nonzero tensor it says precisely that all active sites belong to $S$. Indeed any outside active site is incident to a detectable edge by Lemma~\ref{lem:edge}, and an edge below $X$ can have only active endpoints. The two witnesses $z$ and $C$ come from a rank-two interval, even when the tensor tested has much larger rank.

\section{Recovering the correct direct sum}

Write $p(U)$ for a tensor on $S$ padded by one-dimensional factors. Padding preserves and reflects restriction. In a nonzero comparison between padded tensors each outside map contributes a scalar, and the product of the scalars can be absorbed at one site in $S$. The zero case follows directly. Padding also preserves tensor rank, by padding any decomposition and, in the reverse direction, contracting the padded factors back to scalars.

\begin{example}
With $d=4$ and $S=\{1,2,3\}$ one has
\[
 p(\one)\oplus p(\one)=D_{\{1,2,3,4\}},
 \qquad p(\one\oplus_S\one)=D_{\{1,2,3\}} .
\]
The fourth flattening has rank two on the left and rank one on the right. In particular the padded image need not be closed under the ambient sum.
\end{example}

\begin{proposition}\label{prop:max}
Suppose $a=p(U)$ and $b=p(V)$ have an ambient sum lying in the given interval. Then
\[
 p(U\oplus_S V)=
 \max\{w:P_z(w),\ w\leq a\oplus b\}.
\]
\end{proposition}
\begin{proof}
In each outside space of the ambient sum, send the two branch vectors to the same vector. This realizes the left side by restriction, and it satisfies $P_z$.

For the reverse bound take any nonzero candidate $w$ and realize it with all outside spaces one-dimensional. Compose the restriction maps with projections to those minimal spaces. The resulting outside functionals supply two scalar products $\lambda$ and $\mu$, one per branch. At one chosen site of $S$ precompose the original local map by the block diagonal operator with blocks $\lambda I$ and $\mu I$. With the other maps on $S$ unchanged this obtains the three-site part of $w$ from $U\oplus_S V$. A zero branch scalar is harmless. If there are no outside sites both products equal one. The zero candidate and zero inputs satisfy the formula directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Inside the interval of rank at most $2h$, recover $d$ and choose $z$ as above. Take as domain
\[
 B=\{X:P_z(X),\ X\leq\Delta_h\}.
\]
By the support test and rank preservation, padding identifies this ordered set with the three-site rank-$h$ interval. For $a,b\in B$ the ambient sum always occurs in the input, since $a\oplus b\leq\Delta_{2h}$. Compute the maximum in Proposition~\ref{prop:max} over the \emph{whole} support predicate in the larger interval. Record its value as a sum in $B$ precisely when it lies below $\Delta_h$.

The order of these operations matters. Taking a maximum only among elements of $B$ could discard the true answer before its rank is tested. The larger interval retains the answer even when the desired sum is undefined in the smaller fragment. This gives exactly the required ternary relation. All steps commute with isomorphisms carrying $z$ to another choice, and each triple gives a copy of the same three-site structure.
\end{proof}

\section{Fifteen units suffice for field reconstruction}

We now restrict the input to $\cF_{d,15}(k)$. If $H>15$ we first pass to this interval using the definable diagonal. Choose $z$ as before and work with the supported classes in~\eqref{eq:support}. The transfer of comparisons that we need is
\begin{equation}\label{eq:right}
 X\leq \bigoplus\nolimits_S U_j
 \quad\Longleftrightarrow\quad
 p(X)\leq\bigoplus\nolimits_D p(U_j)
 \quad\text{when }\sum_j R(U_j)\leq15 .
\end{equation}
Here subscripts indicate the sites at which branch labels are introduced. The proof of Proposition~\ref{prop:max} applies to any number of branches, with one scalar per branch. Every intermediate ambient sum exists in the input by the displayed rank bound. Only the tensor on the left of the comparison has to lie in the supported part.

\subsection{The precise data used at three sites}

We recount the labelled-line argument of \cite[Lemma 7.1 and proof of Theorem D]{PM} to specify the comparisons required. Choose an edge below $z$. Within the supported part, let $M_j$ denote the rank-$j$ matrix on that pair with a vector on the third site. We suppress padding when this causes no confusion. Put $M_1=\one$ and take the chosen edge for $M_2$. For $2\leq j\leq15$, $M_j$ is characterized by $M_2\leq M_j$ and the condition that the \emph{entire} nonzero principal ideal is a chain of $j$ elements. In fact a tensor with three active sites has at least two distinct, incomparable edges below it by Lemma~\ref{lem:edge}. With only two active sites the matrix rank classifies the tensor, and its lower interval is the chain of smaller ranks. This step uses just the order on the selected triple.

For $J\subseteq\{1,2,3,4,5\}$ with $|J|\geq3$, set
\[
 n_J=\sum_{j\in J}j,\qquad T_J=\bigoplus_{j\in J} M_j
 \quad\text{at three sites}.
\]
Take the covers of $M_{n_J}$ below $T_J$ and discard those below any modified sum in which $M_i,M_j$ are replaced by $M_{i+j}$. The resulting set $C_J$ represents configurations of distinct points of $\mathbb P^1(k)$ labelled by $J$, up to projectivity, omitting at least one rational point.

For clarity, in the interval with these bounds both matrix sites have full dimension $n_J$. Their restriction maps are invertible on minimal supports. Thus an intermediate tensor has a block presentation $\sum_j v_j\otimes I_j$, where $I_j$ is an identity matrix in the $j$th block. The lower bound means that one functional is nonzero on all $v_j$. A cover has coefficient space of dimension two, since a larger space projects to dimension two retaining that functional, and dimension one gives the lower bound itself. Conversely a strict restriction within the interval must lower the coefficient dimension. In dimension two the determinant polynomial of a slice at $Z$ is, up to a nonzero scalar,
\[
                 \prod_{j\in J} Z(v_j)^j .
\]
Repeated directions allow merging, and a merged sum cannot produce $|J|$ distinct factors. With distinct directions their multiplicities label the points. This uses factorization as a polynomial even over a finite field. Conversely, a projective change and block rescalings implement equivalence. Existence of the functional is exactly the omitted-point condition.

For $|J|\geq4$ and $i\in J$, the deletion of $i$ from $X\in C_J$ is the unique $Y\in C_{J\setminus\{i\}}$ satisfying $X\leq Y\oplus_S M_i$. Indeed deletion gives such a comparison by inserting the missing direction. In any such comparison the map on the two-dimensional coefficient space of $Y$ has rank two, since a collapse would reduce the number of distinct factors. The multiplicities therefore force the remaining labels.

\subsection{Accounting for every sum}

The configuration test uses \eqref{eq:right} with total rank bound $n_J\leq15$. A merged sum uses the same bound since $i+j$ replaces the two old weights. Covers are computed inside the supported part, which is downward closed. For a deletion, first require membership of $Y$ in the smaller configuration set. This ensures
\[
 R(Y)\leq n_J-i,\qquad
 X\leq Y\oplus_S M_i
 \ \Longleftrightarrow\ 
 p(X)\leq p(Y)\oplus_D p(M_i).
\]
For example deleting label 3 from five labels requires at most $12+3$ units. We have recovered all the sets and deletion maps of the three-site construction. It is unnecessary to read the sum of two arbitrary rank-15 classes.

\subsection{From deletion to arithmetic}

We include the remaining step of \cite[\S7]{PM} to show that it makes no further calls to tensor addition. For fields of sizes $2,3,4$ the largest admissible configuration among sizes $3,4,5$ has size respectively none, three or four. This distinguishes those fields. Otherwise every tuple of at most five distinct points omits a point. Put $U=k\setminus\{0,1\}$. Normalize the first three points of a five-tuple to $\infty,0,1$, leaving $x,y\in U$ distinct. Delete labels $5,4,3,2$ in turn. Normalizing the survivors in label order gives a relation in four initially unrelated copies of $U$ with coordinates
\[
           x,\qquad y,\qquad h=y/x,\qquad t=(y-1)/(x-1).
\]
Use the second copy as reference. The unique missing second coordinate at fixed first coordinate is $x$. At fixed $h$ it is $h$, since $y=xh$ would require $x=1$ to give $h$. At fixed $t$ it is $1-t$, since $y=1+t(x-1)$ would then require $x=0$. In each case the inverse formula gives an allowed $x$ or $y$ for every other partner in $U$. Thus missing partners identify the four columns with $x,y,h,z'=1-t$ without prior scalar names.

Adjoin $0,1$. The first three columns give multiplication $y=xh$ on $U$ after filling missing outputs by $1$. Extend at $0,1$ by their usual rules. The first, fourth and second columns give $y=x+(1-x)z'$ with missing outputs filled by $0$, since this expression can equal neither $1$ nor $x$ on $U^2$. For each $x\in U$ its unique zero occurs at $z'=-x/(1-x)$. Multiplication determines $-1$ as the nonidentity square root of one if present and as one otherwise. We can now compute the complement $C(x)=(-x)/z'$ using multiplication alone and set $C(0)=1$, $C(1)=0$. Finally $a+b=aC((-b)/a)$ for $a\ne0$, with $0+b=b$.

\begin{proof}[Proof of Theorem~\ref{thm:field}]
The small interval recovers $d$. Equations~\eqref{eq:support} and \eqref{eq:right} transfer precisely the three-site tests just described, which recover the isomorphism type of $k$ for any choice of triple and edge. An isomorphism transports all these tests. The full ordered semiring determines its bounded fragment. Conversely transport coefficients and local maps by a field isomorphism, with a bijection of sites. This preserves and reflects every operation and order comparison. This answers \cite[\S21, question (2)]{P} for ordinary tensors.
\end{proof}

\begin{corollary}
For fixed $d\geq3$ and $H\geq15$ the complete first-order theories of $\cF_{d,H}(k)$ and $k$ are Turing equivalent.
\end{corollary}
\begin{proof}
All configuration and missing-partner tests above are first-order with boundedly many variables for fixed parameters. Quantify the triple and edge choices existentially, since each yields an isomorphic field. On the three small-field branches evaluate a given sentence using the corresponding finite table. Conversely encode a class by an array of side length $H$ admitting a sum of $H$ pure terms, allowing zeros. Restrictions are existential matrix equations, and equality of classes is mutual restriction. Form the block sum in side length $2H$ and use rectangular maps in both directions to test equality with the proposed output. This translates each fragment sentence effectively into a field sentence, as in \cite[Lemma 6.1]{PM}.
\end{proof}

\clearpage
\section{Scope and finite checks}

The factor two in Theorem~\ref{thm:transfer} pays for forming every ambient sum before testing its rank. We use only subadditivity of tensor rank. The argument gives a sufficient bound and makes no claim of optimality. For a full ordered semiring one can also single out the supported part by the condition $X\leq z^m$ for some $m\geq0$. Indeed $z^m$ is the padded diagonal of size $2^m$, and each three-site tensor has finite rank. Formula~\eqref{eq:support} avoids multiplication altogether. Recovering the field from the bare order remains a distinct question \cite[\S8]{PM}.

As a check on the small-field step, enumerate the coefficient arrays over $\mathbb F_2$ with each local space of dimension two. For each site mark it if its two slices are nonzero and distinct. Independently, for each pair contract all remaining sites against every choice of nonzero covectors and mark both endpoints if a resulting matrix has nonzero determinant. The two masks agreed on every array.
\begin{center}
\begin{tabular}{crr}
\hline
Sites & Arrays tested & Distinct active sets at ranks 1 and 2\\
\hline
2 & 16 & 2\\
3 & 256 & 5\\
4 & 65,536 & 12\\
\hline
\end{tabular}
\end{center}
The last column counts the masks of all nonzero sums of at most two pure tensors. These computations test the support criterion and the interval count. A second check enumerates 16 label sets, 70 merges and 25 deletions. Each of these 111 bounds is at most 15. Starting from projective configurations with independently permuted names in each column, a third check recovers 6,160 addition and multiplication entries from 2,380 five-point classes over fields of orders $5,7,8,9,11,13,16,25,27,31$. It also checks the three small-field branches. This tests the arithmetic after the passage to configurations, without enumerating tensor classes over those fields.


\begin{thebibliography}{9}
\bibitem{P} S. Pineda Montoya.
\emph{Categorical arithmetic tensor geometry: graded spectra and reconstruction of symmetry}.
\href{https://hexagonmath.org/2612.13600v1}{Hexagon 2612.13600v1} (2026), \S21.
\bibitem{PM} S. Pineda Montoya and V. Men{\dj}u{\v{s}}i{\'c}.
\emph{Three-site reconstruction, trace quotients and extensions in exact tensor restriction}.
\href{https://hexagonmath.org/2701.01997v1}{Hexagon 2701.01997v1} (2027), Theorem D and \S\S7--8.
\bibitem{S} V. Strassen.
\emph{The asymptotic spectrum of tensors}.
J. Reine Angew. Math. \textbf{384} (1988), 102--152.
\href{https://doi.org/10.1515/crll.1988.384.102}{doi:10.1515/crll.1988.384.102}.
\end{thebibliography}
\end{document}